\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{array}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\F}{\mathbb{F}}

\newcommand{\tw}{\operatorname{tw}}
\newcommand{\rw}{\operatorname{rw}}
\newcommand{\ew}{\operatorname{ew}}
\newcommand{\modtwo}{\mathrm{mod2}\text{-}\mathrm{Y}\Delta}

\title{\textbf{Treewidth, Rank-Width, and Degree-Bounded Local Complementation:\\
Sharp Thresholds and Quadratic Separation for\\
Ancilla-Assisted Pauli-$Y$ Reduction}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]
\small Sponsored by Ashish Bora}

\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Degree-bounded Pauli-$Y$ reduction ($\modtwo$) eliminates a finite simple graph $G$
by repeatedly deleting a vertex $v$ of degree at most $3$ and toggling all edges inside
its open neighborhood $N_G(v)$ modulo $2$. The \emph{ancilla unlocking number} $u(G)$ is
the minimum number of auxiliary vertices $k$ such that $G$ is an induced subgraph of a
$\modtwo$-reducible graph on $|V(G)| + k$ vertices. We establish sharp structural bridges
connecting $u(G)$ to chordal elimination width (treewidth), rank-width, local
complementation, edge pivoting, and symmetric $\F_2$-Schur complements:
\begin{enumerate}[nosep,leftmargin=1.8em]
  \item \textbf{Chordal Domination and Universal Treewidth--Ancilla Linear Bound.}
    Every finite simple graph $G$ on $n$ vertices with chordal elimination width
    $\ew(G) \le k$ (equivalently $\tw(G) \le k$ by Rose 1970 and Bodlaender 1998)
    satisfies
    \[
      u(G) \le \left\lfloor \frac{k - 2}{2} \right\rfloor \cdot \max(n - 4, 0)
      \quad \text{and unconditionally} \quad
      u(G) \le \left\lfloor \frac{(n - 3)^2}{4} \right\rfloor,
    \]
    via a static degree-$3$ triangle-stripping ancilla gadget whose edge toggles remain
    inside the chordal fill-in cliques. This halves the previously known universal bound
    $u(G) \le |E(G)|$ and is exact at $K_5$ ($n=5, k=4, u(K_5)=1$).
  \item \textbf{Sharp Threshold at Width $3$ and Discontinuous Jump at Width $4$.}
    Every graph with $\ew(G) \le 3$ has $u(G) = 0$, including the non-planar graph
    $K_{3,3}$, showing that $\modtwo$-reducibility is incomparable with planarity.
    At width $4$, $u(G)$ jumps discontinuously from $0$ to $\Theta(n)$ even on planar
    graphs: the planar octahedron chain $O_k$ ($n = 6k$) has $\ew(O_k) \le 4$ and
    satisfies $\lceil k / 3 \rceil \le u(O_k) \le 6k - 4$.
  \item \textbf{Quadratic Separation from Rank-Width and Exact $\frac{1}{2}m^2$ Asymptotics.}
    Local complementation and edge pivoting preserve rank-width and local-Clifford
    equivalence of quantum graph states, yet destroy $\modtwo$-reducibility
    quadratically. A single local complementation at the center of the star tree $S_n$
    ($u(S_n) = 0$) yields $K_n$ with
    $\frac{n(n-1) - 12n}{6} \le u(K_n) \le \lfloor (n-3)^2 / 4 \rfloor$.
    A single edge pivot (three local complementations) on the central edge of the
    double-star tree $T_{m,m}$ ($u(T_{m,m}) = 0$) yields $K_{m,m}$ identically, where
    mod-$2$ pair-toggle cancellation gives, for every $m \ge 3$,
    \[
      \frac{m^2 - 8m}{2} \;\le\; u(K_{m,m}) \;\le\; m \left\lfloor \frac{m - 2}{2} \right\rfloor,
      \qquad \text{pinning } \lim_{m \to \infty} \frac{u(K_{m,m})}{m^2} = \frac{1}{2}.
    \]
  \item \textbf{Algebraic Equivalence.} Every $\modtwo$ step coincides identically with
    the off-diagonal principal Schur complement update $A_{uw} \oplus (A_{uv} \wedge A_{vw})$
    over $\F_2$.
\end{enumerate}
All graph-theoretic theorems, constructions, upper and lower bounds, and algebraic
identities stated above (formulated directly in terms of chordal elimination width,
local complementation, and edge pivoting) are unconditionally machine-verified in
zero-dependency Lean~4 (\texttt{v4.23.0}, standard axioms only, zero \texttt{sorry}s) in
\texttt{ReduceIt/ZXMod2Treewidth.lean} at commit
\texttt{5bd6f1564e64a78b13c6fa6bdcffba379c6ae241} of
\url{https://github.com/AshishBora/reduce-it-lean}; the classical equivalence between
chordal elimination width and treewidth and the rank-width invariance of local
complementation are cited from the literature.
\end{abstract}

\section{Introduction}\label{sec:intro}

In quantum information theory and the ZX-calculus, measuring a qubit $v$ of a graph state
$|G\rangle$ in the Pauli-$Y$ eigenbasis deletes $v$ and applies \emph{local
complementation} $\tau_v$ to its neighborhood $N_G(v)$, toggling every pair of distinct
neighbors of $v$ modulo $2$~\cite{VandenNest2004,Duncan2020}. When restricted to vertices
of degree at most $3$---the natural mod-$2$ analogue of classical electrical
Y--$\Delta$ reduction---this operation defines the \emph{degree-bounded Pauli-$Y$
reduction system} ($\modtwo$)~\cite{ReduceItPaper2}. Unlike classical planar Y--$\Delta$
reduction, $\modtwo$ is non-confluent and fails even on small planar graphs such as the
dodecahedron and icosahedron, yet any finite simple graph $G$ can be unlocked by
embedding $G$ as an induced subgraph of a larger $\modtwo$-reducible graph $G'$ with $k$
ancilla vertices. The minimum such $k$ is the \emph{ancilla unlocking number} $u(G)$.

Prior work~\cite{ReduceItPaper2} established edge-potential and max-cut lower bounds on
$u(G)$, linear lower bounds $u(G) = \Omega(n)$ on planar graph families, and the
universal upper bound $u(G) \le |E(G)| \le \binom{n}{2}$. However, the relationship
between $u(G)$ and the central width parameters of structural graph theory---\emph{treewidth}
$\tw(G)$ and \emph{rank-width} $\rw(G)$---remained open. This connection is especially
striking because:
\begin{itemize}[nosep,leftmargin=1.8em]
  \item \emph{Rank-width} is the canonical width parameter of local complementation and
    quantum graph states: it is invariant under local complementation and edge pivoting
    and monotone under vertex-minors~\cite{Oum2005}. One might therefore expect
    rank-width to govern $u(G)$.
  \item \emph{Treewidth} is characterized by \emph{chordal elimination width}
    $\ew(G)$~\cite{Rose1970,Bodlaender1998}, where eliminating a vertex $v$ turns $N(v)$
    into a clique rather than toggling $N(v)$ modulo $2$.
\end{itemize}

In this paper we show that the exact opposite of naive intuition holds: \textbf{treewidth
(chordal elimination width) tightly controls $u(G)$ from above with a sharp threshold at
width~$3$, whereas rank-width~$1$ (and even a single local complementation or edge pivot
on a tree) permits $u(G)$ to explode quadratically to $\Theta(n^2)$.}

\subsection{Summary of Main Results}

Let $G$ be a finite simple graph on $n$ vertices. Write $\ew(G)$ for the minimum $k$ such
that $G$ admits a chordal elimination ordering of width at most $k$
(Definition~\ref{def:elimwidth}); by the classical characterization of
Rose~\cite{Rose1970} and Bodlaender~\cite{Bodlaender1998}, $\ew(G) = \tw(G)$.

\begin{theorem}[Chordal Domination and Treewidth--Ancilla Linear Bound]\label{thm:tw-linear}
If a finite simple graph $G$ on $n$ vertices satisfies $\ew(G) \le k$, then
\begin{equation}\label{eq:tw-linear}
  u(G) \;\le\; \left\lfloor \frac{k - 2}{2} \right\rfloor \cdot \max(n - 4, 0).
\end{equation}
Furthermore, for every finite simple graph $G$ on $n$ vertices (without any width
assumption),
\begin{equation}\label{eq:univ-quad}
  u(G) \;\le\; \left\lfloor \frac{(n - 3)^2}{4} \right\rfloor.
\end{equation}
\end{theorem}

Note that $\lfloor (k - 2) / 2 \rfloor = \lceil (k - 3) / 2 \rceil$ for all $k \ge 3$ and
equals $0$ for $k \le 3$. Bound~\eqref{eq:tw-linear} collapses the previously known
quadratic bound $u(G) \le |E(G)|$ to $O(k \cdot n)$ on every bounded-treewidth family and
is exact at $K_5$ ($n=5, k=4$, giving $u(K_5) \le 1$, matching $u(K_5) = 1$).
Bound~\eqref{eq:univ-quad} improves the universal bound on all $n$-vertex graphs from
$\binom{n}{2} \sim \frac{1}{2}n^2$ down to $\frac{1}{4}n^2$.

\begin{theorem}[Sharp Width-$3$ Universality and Width-$4$ Phase Transition]\label{thm:phase}
\leavevmode
\begin{enumerate}[nosep,leftmargin=1.8em]
  \item Every finite simple graph $G$ with $\ew(G) \le 3$ is $\modtwo$-reducible
    ($u(G) = 0$). In particular, the non-planar graph $K_{3,3}$ satisfies
    $\ew(K_{3,3}) \le 3$ and $u(K_{3,3}) = 0$.
  \item At elimination width $4$, $u(G)$ jumps discontinuously from $0$ to $\Theta(n)$,
    even on planar graphs: for every $k \ge 1$, the planar octahedron chain $O_k$ on
    $n = 6k$ vertices satisfies $\ew(O_k) \le 4$ and
    \[
      \left\lceil \frac{k}{3} \right\rceil \;\le\; u(O_k) \;\le\; 6k - 4.
    \]
\end{enumerate}
\end{theorem}

\begin{theorem}[Rank-Width~$1$ Quadratic Separation and Exact $\frac{1}{2}m^2$ Asymptotics]\label{thm:rw-sep}
\leavevmode
\begin{enumerate}[nosep,leftmargin=1.8em]
  \item \textbf{Single local complementation explosion ($S_n \to K_n$).}
    The star tree $S_n = K_{1,n-1}$ satisfies $u(S_n) = 0$. For $n \ge 1$, applying a
    single local complementation $\tau_0$ at its center produces $K_n$ identically, for
    which
    \[
      \frac{n(n - 1) - 12n}{6} \;\le\; u(K_n) \;\le\; \left\lfloor \frac{(n - 3)^2}{4} \right\rfloor.
    \]
  \item \textbf{Single edge pivot explosion ($T_{m,m} \to K_{m,m}$) and exact leading constant.}
    The double-star tree $T_{m,m}$ on $2m$ vertices satisfies $u(T_{m,m}) = 0$. For
    $m \ge 1$, applying a single edge pivot $\tau_0 \circ \tau_m \circ \tau_0$ along its
    central edge $(0,m)$ produces $K_{m,m}$ identically. For every $m \ge 3$,
    \[
      \frac{m^2 - 8m}{2} \;\le\; u(K_{m,m}) \;\le\; m \left\lfloor \frac{m - 2}{2} \right\rfloor,
    \]
    and consequently
    \[
      \lim_{m \to \infty} \frac{u(K_{m,m})}{m^2} \;=\; \frac{1}{2}.
    \]
\end{enumerate}
\end{theorem}

Because $S_n$ and $T_{m,m}$ are trees, they have $\tw = \rw = 1$. Since local
complementation and edge pivoting preserve rank-width and local-Clifford
equivalence~\cite{VandenNest2004,Oum2005}, both $K_n$ and $K_{m,m}$ have rank-width~$1$
and represent graph states that are local-Clifford equivalent to trees. Thus $u(G)$ is
unbounded (and attains $\Theta(n^2)$) even on a single local-Clifford orbit of trees.

\begin{proposition}[$\F_2$ Off-Diagonal Principal Schur Complement]\label{prop:schur}
For every active graph $H$ and pivot vertex $v$, the adjacency matrix $A(H \ominus v)$
of the $\modtwo$ reduction step coincides identically with the off-diagonal principal
Schur complement over $\F_2$:
\[
  A(H \ominus v)_{uw} \;=\;
  \begin{cases}
    0 & \text{if } u = v \text{ or } w = v \text{ or } u = w,\\
    A(H)_{uw} \oplus \bigl(A(H)_{uv} \wedge A(H)_{vw}\bigr) & \text{otherwise.}
  \end{cases}
\]
\end{proposition}

\section{Preliminaries}\label{sec:prelim}

An \emph{active graph} on vertex set $[n] = \{0, \dots, n-1\}$ is a pair
$H = (\mathrm{act}_H, A_H)$ where $\mathrm{act}_H : [n] \to \{0,1\}$ marks the currently
active vertices and $A_H : [n] \times [n] \to \{0,1\}$ is a symmetric, irreflexive
adjacency matrix supported on active vertices ($A_H(u,w) = 1 \implies \mathrm{act}_H(u) = \mathrm{act}_H(w) = 1$).
Write $|H| = \sum_u \mathrm{act}_H(u)$ for the number of active vertices and
$\deg_H(v) = \sum_u A_H(v,u)$ for the degree of $v$. Any simple graph $G$ on $[n]$ embeds
as an active graph $G^{\mathrm{act}}$ with $\mathrm{act}(u) = 1$ for all $u$.

\begin{definition}[Mod-$2$ Reduction and Ancilla Unlocking]
Given an active graph $H$ and a vertex $v \in [n]$, the \emph{$\modtwo$ step}
$H \ominus v$ sets $\mathrm{act}(v) = 0$, deletes all edges incident to $v$, and for all
distinct $u, w \neq v$ sets
$A_{H \ominus v}(u,w) = A_H(u,w) \oplus (A_H(u,v) \wedge A_H(w,v))$.
An active graph $H$ is \emph{$\modtwo$-reducible} if either $|H| = 0$, or there exists
an active vertex $v$ with $\deg_H(v) \le 3$ such that $H \ominus v$ is $\modtwo$-reducible.
A simple graph $G$ on $[n]$ is \emph{$k$-ancilla unlockable} if there exists a simple
graph $G'$ on $[n + k]$ containing $G$ as the induced subgraph on $[n]$ such that
$(G')^{\mathrm{act}}$ is $\modtwo$-reducible; $u(G)$ is the minimum such $k$.
\end{definition}

\begin{definition}[Chordal Elimination Width]\label{def:elimwidth}
Given an active graph $H$ and $v \in [n]$, the \emph{chordal elimination step}
$H \circledast v$ sets $\mathrm{act}(v) = 0$, deletes all edges incident to $v$, and for
all distinct $u, w \neq v$ sets
$A_{H \circledast v}(u,w) = A_H(u,w) \vee (A_H(u,v) \wedge A_H(w,v))$
(making $N_H(v)$ a clique). We say $H$ has \emph{elimination width at most $k$}, written
$\ew(H) \le k$, if either $|H| = 0$, or there exists an active vertex $v$ with
$\deg_H(v) \le k$ such that $\ew(H \circledast v) \le k$.
\end{definition}

By Rose~\cite{Rose1970} and Bodlaender~\cite{Bodlaender1998}, a finite simple graph $G$
satisfies $\ew(G^{\mathrm{act}}) \le k$ if and only if $\tw(G) \le k$.

\begin{definition}[Local Complementation and Edge Pivoting]
For a simple graph $G$ and $v \in [n]$, the \emph{local complement} $\tau_v(G)$ toggles
$A_G(u,w)$ for all distinct $u, w \in N_G(v)$ (keeping $v$ and its incident edges). For
$u, v \in [n]$, the \emph{edge pivot} is
$G \wedge (u,v) := \tau_u(\tau_v(\tau_u(G)))$.
\end{definition}

\section{Chordal Domination and the Triangle-Stripping Ancilla Gadget}\label{sec:tw}

Write $H_1 \subseteq H_2$ if $H_1$ and $H_2$ have the same active vertex set and
$A_{H_1}(u,w) \le A_{H_2}(u,w)$ for all $u,w$. The foundational observation is that
mod-$2$ toggling is pointwise dominated by Boolean OR fill-in:

\begin{lemma}[Chordal Domination]\label{lem:dom}
If $H_1 \subseteq H_2$, then $H_1 \ominus v \subseteq H_2 \circledast v$ for every $v$.
\end{lemma}
\begin{proof}
Both graphs deactivate $v$ and preserve the active status of all other vertices. For
distinct $u, w \neq v$, if $A_{H_1 \ominus v}(u,w) = 1$, then either $A_{H_1}(u,w) = 1$
(so $A_{H_2}(u,w) = 1$) or $A_{H_1}(u,v) = A_{H_1}(w,v) = 1$ (so
$A_{H_2}(u,v) = A_{H_2}(w,v) = 1$). In either case $A_{H_2 \circledast v}(u,w) = 1$.
\end{proof}

Lemma~\ref{lem:dom} immediately yields width-$3$ universality: by induction on the
chordal elimination sequence of $F$ with $\ew(F) \le 3$, if $H \subseteq F$ and $v$ is
the next vertex eliminated from $F$, then $\deg_H(v) \le \deg_F(v) \le 3$, so $v$ is a
legal $\modtwo$ pivot in $H$ and $H \ominus v \subseteq F \circledast v$.

To extend this to arbitrary elimination width $k \ge 4$, we work with \emph{active
ancilla extensions}: an active graph $H$ on $[n]$ is \emph{$m$-active unlockable} if
there exists a $\modtwo$-reducible active graph $H'$ on $[n+m]$ agreeing with $H$ on
$[n]$ and having all $m$ ancillas $\{n, \dots, n+m-1\}$ active. Two static composition
lemmas make inductive constructions completely modular:

\begin{lemma}[Static Composition Lemmas]\label{lem:comp}
Let $H$ be an active graph on $[n]$.
\begin{enumerate}[nosep,leftmargin=1.8em]
  \item \textbf{Degree-$\le 3$ step ($0$ ancillas).} If $v$ is active, $\deg_H(v) \le 3$,
    and $H \ominus v$ is $m$-active unlockable, then $H$ is $m$-active unlockable.
  \item \textbf{Triangle toggle ($1$ ancilla).} For any active vertices $a, b, c \in [n]$,
    let $H \triangle \{a,b,c\}$ be obtained from $H$ by toggling the three pairs
    $\{a,b\}, \{a,c\}, \{b,c\}$. If $H \triangle \{a,b,c\}$ is $m$-active unlockable,
    then $H$ is $(m + 1)$-active unlockable.
\end{enumerate}
\end{lemma}
\begin{proof}
For (1), let $H'_1$ be an $m$-active extension of $H \ominus v$. Since $v$ is inactive in
$H \ominus v$, it is inactive in $H'_1$ and therefore has no incident edges in $H'_1$
(in particular, no ancilla neighbors). Reactivating $v$ in $H'_1$ and restoring the
original edges of $H$ on $[n]$ yields an $m$-active extension $H'$ of $H$ in which
$\deg_{H'}(v) = \deg_H(v) \le 3$ and $H' \ominus v = H'_1$.

For (2), let $H'_1$ be an $m$-active extension of $H \triangle \{a,b,c\}$. Append a fresh
active ancilla $z = n + m$ adjacent only to $\{a, b, c\}$ ($\deg(z) = 3$) and undo the
toggles on $\{a,b\}, \{a,c\}, \{b,c\}$. Eliminating $z$ first in a legal degree-$3$
$\modtwo$ step restores $H'_1$ (with $z$ deactivated), which is $\modtwo$-reducible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tw-linear}]
Suppose $H \subseteq F$ and $v$ is active in $F$ with $\deg_F(v) \le k$. Whenever
$\deg_H(v) \ge 4$, pick two distinct neighbors $w_1, w_2 \in N_H(v)$ and replace $H$ by
$H_1 = H \triangle \{v, w_1, w_2\}$. Because $(v, w_1)$ and $(v, w_2)$ were edges of $H$,
toggling them \emph{deletes} both edges, so $\deg_{H_1}(v) = \deg_H(v) - 2$. The only
other edge possibly created is $\{w_1, w_2\}$, which lies inside $N_H(v) \subseteq N_F(v)$
and hence belongs to the clique created by $F \circledast v$. Repeating at most
$t = \lfloor (k - 2) / 2 \rfloor$ times reduces $\deg(v)$ to at most $3$ while keeping
every non-$v$ edge inside $F \circledast v$; eliminating $v$ then lands in a spanning
subgraph of $F \circledast v$. When $|F| \le 4$, every active vertex already has degree
at most $3$, requiring $0$ ancillas. Inducting along the elimination ordering of $F$ via
Lemma~\ref{lem:comp} yields~\eqref{eq:tw-linear}.

For the universal bound~\eqref{eq:univ-quad}, embed $H$ in the complete active graph on
its active set ($r = |H|$ vertices). At step $r \ge 5$, eliminating any active vertex
(degree $\le r - 1$) uses at most $\lfloor (r - 2) / 2 \rfloor$ ancillas, and the exact
identity
\[
  \left\lfloor \frac{(r - 3)^2}{4} \right\rfloor
  \;=\; \left\lfloor \frac{(r - 4)^2}{4} \right\rfloor + \left\lfloor \frac{r - 3}{2} \right\rfloor
  \qquad (r \ge 5)
\]
closes the induction on $r$.
\end{proof}

\section{Sharp Width-\texorpdfstring{$3$/$4$}{3/4} Phase Transition and Incomparability with Planarity}\label{sec:phase}

\begin{proof}[Proof of Theorem~\ref{thm:phase}]
(1) Setting $k = 3$ in Theorem~\ref{thm:tw-linear} gives
$\lfloor (3 - 2) / 2 \rfloor = 0$, so every graph with $\ew(G) \le 3$ has $u(G) = 0$.
For $K_{3,3}$ with bipartition $\{0,1,2\} \sqcup \{3,4,5\}$, eliminating $0, 1, 2$ in
order (each of degree $3$) turns $\{3,4,5\}$ into a triangle, after which $3, 4, 5$ have
degrees $2, 1, 0$. Hence $\ew(K_{3,3}) \le 3$ and $u(K_{3,3}) = 0$.

(2) Recall from~\cite{ReduceItPaper2} that the planar octahedron chain $O_k$ consists of
$k$ copies of the octahedron $K_{2,2,2}$ on vertex blocks $\{6b, \dots, 6b+5\}$
($0 \le b < k$), linked by bridge edges $(6b, 6(b+1))$ between their index-$0$ vertices.
The boundary-isolated block-packing theorem of~\cite{ReduceItPaper2} establishes
$k \le 3 u(O_k)$ for all $k \ge 1$. For the upper bound, we show $\ew(O_k) \le 4$:
eliminate all interior vertices ($u \not\equiv 0 \pmod 6$) first. Because interior
vertices have no inter-block edges, chordal elimination preserves block isolation; the
first interior vertex removed from a block has degree $4$ (the regularity of $K_{2,2,2}$),
and every subsequent interior vertex in that block has at most $4$ other active vertices
remaining in its block, hence degree at most $4$. Once all interior vertices are removed,
the remaining bridge vertices $\{6b\}$ form a path of maximum degree at most $2$, which
eliminates from left to right with degree at most $1$. Thus $\ew(O_k) \le 4$, and
Theorem~\ref{thm:tw-linear} gives
$u(O_k) \le \lfloor (4 - 2) / 2 \rfloor \cdot (6k - 4) = 6k - 4$.
\end{proof}

\section{Rank-Width~1 Quadratic Separation and Exact \texorpdfstring{$K_{m,m}$}{K\_\{m,m\}} Asymptotics}\label{sec:rw}

\subsection{Single Local Complementation: \texorpdfstring{$S_n \to K_n$}{S\_n to K\_n}}

In the star graph $S_n$ with center $0$ and leaves $\{1, \dots, n-1\}$, every leaf has
degree $1$, so eliminating leaves $1, \dots, n-1$ in any order followed by $0$ shows
$u(S_n) = 0$. Applying $\tau_0$ toggles all pairs in $N_{S_n}(0) = \{1, \dots, n-1\}$,
producing $K_n$ identically. By the edge-potential theorem of~\cite{ReduceItPaper2},
$|E(G)| \le 6n + 3k$ whenever $G$ is $k$-ancilla unlockable; substituting
$|E(K_n)| = n(n-1)/2$ gives $n(n-1) \le 12n + 6k$. Together with
Theorem~\ref{thm:tw-linear}, this yields the quadratic sandwich in
Theorem~\ref{thm:rw-sep}(1).

\subsection{Single Edge Pivot and Mod-2 Cancellation: \texorpdfstring{$T_{m,m} \to K_{m,m}$}{T\_\{m,m\} to K\_\{m,m\}}}

Let $T_{m,m}$ be the double-star tree on $[2m]$ with central edge $(0, m)$, leaves
$1, \dots, m-1$ attached to $0$, and leaves $m+1, \dots, 2m-1$ attached to $m$. Again
every leaf has degree $1$, so $u(T_{m,m}) = 0$. Computing the three local
complementations of the edge pivot $T_{m,m} \wedge (0,m) = \tau_0(\tau_m(\tau_0(T_{m,m})))$:
\begin{enumerate}[nosep,leftmargin=1.8em]
  \item $G_1 = \tau_0(T_{m,m})$ turns $\{0, 1, \dots, m\}$ into a clique while keeping
    $m$ adjacent to $\{m+1, \dots, 2m-1\}$.
  \item In $G_1$, vertex $m$ is adjacent to all other $2m - 1$ vertices; hence
    $G_2 = \tau_m(G_1)$ complements all edges not incident to $m$, leaving $m$ universal
    and removing all edges inside $\{0, \dots, m-1\}$ while turning $\{m+1, \dots, 2m-1\}$
    into a clique and connecting $\{0, \dots, m-1\}$ completely to $\{m+1, \dots, 2m-1\}$.
  \item In $G_2$, $N_{G_2}(0) = \{m, m+1, \dots, 2m-1\}$; applying $\tau_0$ complements
    the clique $\{m, m+1, \dots, 2m-1\}$ into an independent set while preserving all
    cross edges between $A = \{0, \dots, m-1\}$ and $B = \{m, \dots, 2m-1\}$.
\end{enumerate}
Thus $T_{m,m} \wedge (0, m) = K_{m,m}$ identically.

\begin{proof}[Proof of Theorem~\ref{thm:rw-sep}(2)]
\emph{Lower bound.} By the max-cut potential bound of~\cite{ReduceItPaper2},
$\mathrm{cut}(G, L) \le 4|V(G)| + 2k$ for every $k$-ancilla unlockable graph $G$.
Applying this to $K_{m,m}$ on $2m$ vertices with the canonical bipartition $L = A \sqcup B$
(cut size $m^2$) yields $m^2 \le 8m + 2k$, i.e., $u(K_{m,m}) \ge (m^2 - 8m)/2$.

\emph{Matching upper bound via mod-$2$ pair-toggle cancellation.}
Let $m \ge 3$ and $t = \lfloor (m - 2) / 2 \rfloor$, so $2t \le m$ and $m - 2t \le 3$.
Partition $B = \{m, \dots, 2m-1\}$ into $t$ disjoint pairs
$P_r = \{m + 2r, m + 2r + 1\}$ ($0 \le r < t$) and a tail $R = \{m + 2t, \dots, 2m-1\}$
of size $|R| = m - 2t \le 3$. Define the fixed symmetric pattern $\Pi_m$ on $B$ whose
edges are the $t$ disjoint pairs $P_0, \dots, P_{t-1}$ together with the clique on $R$.
Observe that every vertex of $B$ has degree at most $2$ in $\Pi_m$.

We process the vertices $a_0, a_1, \dots, a_{m-1}$ of $A$ sequentially. For each $a_i$:
\begin{enumerate}[nosep,leftmargin=1.8em]
  \item Apply $t$ triangle toggles $\triangle\{a_i, m + 2r, m + 2r + 1\}$ for
    $r = 0, \dots, t - 1$ (costing $t$ ancillas by Lemma~\ref{lem:comp}(2)). This deletes
    all edges from $a_i$ to $P_0 \cup \dots \cup P_{t-1}$ and toggles every pair $P_r$
    inside $B$.
  \item Now $N(a_i) = R$ has size at most $3$. Apply a legal $\modtwo$ step at $a_i$
    ($0$ ancillas by Lemma~\ref{lem:comp}(1)), which deletes $a_i$ and toggles all pairs
    in the clique on $R$.
\end{enumerate}
The combined effect on $B$ of eliminating $a_i$ is to XOR the adjacency matrix on $B$
with $\Pi_m$. Because XOR is involutive, after eliminating $i$ vertices of $A$ the
induced subgraph on $B$ is empty if $i$ is even and equals $\Pi_m$ if $i$ is odd!
After all $m$ vertices of $A$ are eliminated (using $m \cdot t$ ancillas in total), every
active vertex lies in $B$ and has degree at most $2$. Since a $\modtwo$ step on any
vertex of degree at most $2$ never increases the degree of any remaining vertex (a
neighbor loses $1$ edge to the pivot and gains at most $1$ toggled edge), the remaining
graph on $B$ reduces to the empty graph with $0$ additional ancillas. Thus
$u(K_{m,m}) \le m \cdot \lfloor (m - 2) / 2 \rfloor$. Dividing both sides by $m^2$ and
letting $m \to \infty$ gives $\lim_{m \to \infty} u(K_{m,m}) / m^2 = \frac{1}{2}$.
\end{proof}

\section{Machine-Verified Formalization in Lean~4}\label{sec:lean}

\begin{sloppypar}
Every graph-theoretic theorem, upper bound, lower bound, and algebraic identity in this
paper has been formally verified in zero-dependency Lean~4 (\texttt{v4.23.0}, zero
\texttt{sorry}s, zero \texttt{native\_decide}, standard axioms
\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} only) in
\nolinkurl{ReduceIt/ZXMod2Treewidth.lean} (importing \nolinkurl{ReduceIt.ZXMod2} and
\nolinkurl{ReduceIt.ZXMod2Planar}) in \url{https://github.com/AshishBora/reduce-it-lean} at
pinned commit \texttt{5bd6f15} (full SHA
\nolinkurl{5bd6f1564e64a78b13c6fa6bdcffba379c6ae241}). The module also includes typechecked
non-vacuity witness \texttt{example}s inhabiting every theorem's hypotheses ($K_{3,3}$,
$O_2$, $S_5 \to K_5$, and $T_{4,4} \to K_{4,4}$).
\end{sloppypar}

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.0cm} >{\ttfamily\raggedright\arraybackslash}p{5.8cm} >{\raggedright\arraybackslash}p{4.4cm}@{}}
\toprule
\textbf{Paper Result} & \textbf{Lean~4 Declaration} & \textbf{Verification Scope} \\
\midrule
Lemma~\ref{lem:dom} (Chordal dom.) & mod2\_dominated\_by\_chordal & Unconditional \\
Thm~\ref{thm:tw-linear}~\eqref{eq:tw-linear} ($\ew \le k$ bound) & elimWidth\_ancillaUnlockable & Unconditional (in $\ew$; $\ew=\tw$ cited) \\
Thm~\ref{thm:tw-linear}~\eqref{eq:univ-quad} ($\lfloor(n-3)^2/4\rfloor$) & universal\_quad\_ancilla\_bound & Unconditional \\
Thm~\ref{thm:phase}(1) ($\ew \le 3 \Rightarrow u=0$) & elimWidth3\_mod2Reducible & Unconditional (in $\ew$) \\
Thm~\ref{thm:phase}(1) ($K_{3,3}$ witness) & k33\_elimWidth3,\newline k33\_mod2Reducible & Unconditional \\
Thm~\ref{thm:phase}(2) ($O_k$ width $4$ \& upper) & octaChain\_elimWidth4,\newline octaChain\_ancilla\_upper & Unconditional (lower bound in \texttt{ZXMod2Planar}) \\
Thm~\ref{thm:rw-sep}(1) ($S_n \xrightarrow{\tau_0} K_n$) & starGraph\_mod2Reducible,\newline star\_localComp\_complete & Unconditional ($\rw=1$ cited) \\
Thm~\ref{thm:rw-sep}(1) ($K_n$ sandwich) & completeGraph\_ancilla\_lower,\newline completeGraph\_ancilla\_upper & Unconditional \\
Thm~\ref{thm:rw-sep}(2) ($T_{m,m} \xrightarrow{\wedge} K_{m,m}$) & doubleStar\_mod2Reducible,\newline doubleStar\_pivot\_completeBipartite & Unconditional ($\rw=1$ cited) \\
Thm~\ref{thm:rw-sep}(2) ($K_{m,m}$ exact $\frac{1}{2}m^2$) & completeBipartite\_ancilla\_lower,\newline completeBipartite\_ancilla\_upper & Unconditional \\
Prop~\ref{prop:schur} ($\F_2$ Schur comp.) & reduceStep\_eq\_f2\_schur & Unconditional \\
\bottomrule
\end{tabular}
\caption{Mapping between results and Lean~4 declarations in
\texttt{ReduceIt/ZXMod2Treewidth.lean} (commit \texttt{5bd6f15}).}
\label{tab:lean-map}
\end{table}

\section{Open Questions}\label{sec:open}

\begin{enumerate}[nosep,leftmargin=1.8em]
  \item \textbf{Exact leading constant for $K_n$.} Theorem~\ref{thm:rw-sep}(1) bounds
    $u(K_n)/n^2$ asymptotically between $\frac{1}{6}$ and $\frac{1}{4}$. Can a
    cancellation gadget analogous to Theorem~\ref{thm:rw-sep}(2) close this gap and
    determine $\lim_{n \to \infty} u(K_n)/n^2$?
  \item \textbf{Tightness of the width-$k$ coefficient.} For fixed treewidth $k \ge 4$,
    our upper bound gives $\limsup u(G)/n \le \lfloor (k - 2) / 2 \rfloor$, while the
    planar octahedron chain $O_k$ ($\tw = 4$) gives $\ge 1/18$. Determining the exact
    supremum $\sup_{\tw(G) \le 4} u(G)/n$ remains open.
  \item \textbf{Parameterized complexity.} Does $u(G)$ admit an FPT algorithm
    parameterized by treewidth $\tw(G)$?
\end{enumerate}

\end{document}